\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage{xcolor,hyperref}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=black,citecolor=teal,
pdfauthor={Jiarui Zhang},pdftitle={A four-dimensional counterexample to virtual standardness in Iwasawa algebras}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\DeclareMathSizes{10.95}{10.95}{8}{8}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\Fp}{\mathbb F_p}

\newcommand{\ang}[1]{\langle #1\rangle}

\newcommand{\La}{\Lambda}
\newcommand{\vp}{v_p}

\title{A four-dimensional counterexample to virtual standardness in Iwasawa algebras}
\author{\href{https://orcid.org/0009-0007-3220-6520}{Jiarui Zhang}}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
For each odd prime $p$, we construct a four-dimensional solvable uniform pro-$p$ group and a faithful completely prime ideal of its integral Iwasawa algebra, with $p$ absent from the ideal. The contraction to every open subgroup fails to be generated by central elements. This is a counterexample to the virtual-standardness assertion of Jones's Conjecture 1.2. The argument uses two explicit invariant relations and an elimination polynomial that survives every open restriction. An accompanying Lean development checks the core construction and the non-generation statements; the standard analytic dimension identification is cited separately.
\end{abstract}
\section{Statement and context}

Fix an odd prime $p$. For a compact $p$-adic analytic pro-$p$ group $G$ we write
\[
 \Lambda_G=\Zp[[G]]=\varprojlim_{N\trianglelefteq_o G}\Zp[G/N].
\]
For a closed subgroup $U$, the inclusions of its finite images into those of $G$ induce an injective map $\Zp[[U]]\to\Zp[[G]]$: the quotient system from intersections with open normal subgroups of $G$ is cofinal in $U$, and at every level the map on group bases is injective. We use this inclusion for contractions.
For a two-sided ideal $P$, put $P^\dagger=\{g\in G:g-1\in P\}$. We call $P$ faithful if $P^\dagger=1$, horizontal if $p\notin P$, and completely prime if its quotient is a nonzero ring without zero divisors. Central generation means generation as a two-sided ideal by the elements of $P$ in the ring centre; for central generators this agrees with right ideal generation.

We use virtual standardness in the sense of Jones \cite[Definition 1.1]{Jones}. A standard prime of $\Lambda_G$ has torsion-free group quotient $G/P^\dagger$, with the image of the prime centrally generated there. A virtually standard prime contracts on some open normal subgroup to a finite intersection of standard primes. Our negative example also excludes a single standard contraction and requires no normality of the open subgroup.

\begin{theorem}\label{th:first}
For every odd prime $p$ there is a solvable uniform group of dimension four and a faithful horizontal completely prime ideal $P$ of $\ZZ_p[[G]]$ such that $P\cap\ZZ_p[[U]]$ is not centrally generated for \emph{any} open subgroup $U$. In particular $P$ is not virtually standard.
\end{theorem}

This contradicts the first assertion of \cite[Conjecture 1.2]{Jones}. The separate assertion about primes containing $p$ is unaffected. It concerns a nonnilpotent solvable group and does not address the nilpotent primitive-ideal result or the recent nilpotent results of \cite{JW26}.

\section{A four-dimensional counterexample}\label{example}

Fix an odd prime $p$. Put $a=1+p$, $q=a^{p^2}$. Use multiplicative coordinates $x,y,z$ on $A=\Zp^3$ and write $\Gamma=\overline{\ang\gamma}\simeq\Zp$. Let $\gamma$ act on $A$ by
\begin{equation}\label{eg}
       x\longmapsto xy^{p^2},\qquad y\longmapsto y,\qquad
       z\longmapsto z^q .
\end{equation}
Write $T^u(r,s,t)=(r,s+p^2ur,q^ut)$ for $u\in\Zp$,
where $q^u=\exp(u\log q)$. The integral $p$-adic exponential and logarithm on $p\Zp$ and $1+p\Zp$ are mutually inverse (see \cite[Corollary 6.25]{DDMS}). These formulas give a continuous action. Since $q=(1+p)^{p^2}$, the binomial formula gives $v_p(q-1)=3$ and $v_p(q^{p^n}-1)=3+n$. Give $G=A\rtimes\Gamma$ the product topology and the multiplication
\[
 (v,u)(v',u')=(v+T^u v',u+u').
\]
Reduction of the four coordinates modulo $p^n$ is a homomorphism to a finite group of order $p^{4n}$: $q^{p^n}\equiv1\pmod{p^n}$ and the shear has the same compatibility. The kernels form a neighbourhood basis and the reductions are onto, so compactness identifies $G$ with their inverse limit. Thus $G$ is pro-$p$. It is metabelian, with abelian normal subgroup $A$ and abelian quotient. It is torsion-free since both are torsion-free, and the four coordinate generators generate it topologically.

Let $G^p$ denote the subgroup generated by $p$th powers. The image modulo $p$ is elementary abelian. Conversely, every element in the kernel, with all four coordinates in $p\Zp$, is the product of a $p$th power in $A$ and a $p$th power in $\Gamma$. Therefore the kernel is $G^p$, which is closed and of index $p^4$. The derived subgroup is contained in it, so $G$ is powerful. By Definition 4.1 and Theorem 4.5 of \cite{DDMS}, $G$ is uniform; the Frattini formula and Definition 4.7, together with Theorems 8.32 and 8.36, identify its analytic dimension as $\log_p[G:G^p]=4$.
The dimension can also be read off directly. The four coordinates give an open chart in $\QQ_p^4$, and multiplication and inversion are analytic there by the series for $\exp(\pm u\log q)$.
Non-nilpotence follows by repeatedly commuting $z$ with $\gamma$: the resulting exponents, up to sign and units, are powers of the nonzero $q-1$ in $\Zp$.

\paragraph{A central support fact.}
In this group $Z(G)=\overline{\ang y}$. For $u\in\Zp$, the action of $\gamma^u$ on $(x^r,y^s,z^t)$ has coordinates $(r,s+up^2r,q^ut)$. The $p$-adic logarithm is injective on $1+p\Zp$, so $q^u\ne1$ if $u\ne0$. Thus an element with nonzero $\Gamma$ coordinate cannot commute with any open subgroup of $A$. An element of $A$ commuting with a nonzero power of $\gamma$ must have $x$ and $z$ coordinates zero. Every open subgroup contains suitable nonzero $p$-powers of $x,z,\gamma$, proving $Z(U)=U\cap Z(G)$ for every open $U$.

In fact if an element of $G$ centralizes any open subgroup, the same coordinate argument forces it into $\overline{\ang y}$. We now prove the ring-centre identity $Z(\Lambda_U)=\Zp[[Z(U)]]$ for each open $U$. Identify an element of the completed group ring with its compatible $\Zp$-valued masses of clopen sets. Let $\mu$ be invariant under conjugation by $U$, and $C$ a clopen subset disjoint from $Z(U)$. Choose an open normal subgroup $N$ of $U$ such that $C$ is a union of cosets of $N$. Conjugation by $N$ preserves $C$.

Take a decreasing cofinal sequence of open normal subgroups $N_j\subset N$ of $U$. In each finite quotient $U/N_j$, the $N$-conjugation orbits in the image of $C$ have power-of-$p$ cardinality. They grow uniformly: otherwise, for some integer $d$, the nonempty clopen subsets of $C$ whose image has orbit size at most $p^d$ would persist at arbitrarily large $j$. These subsets are nested. Compactness supplies $g\in C$ with all such orbit sizes bounded. The decreasing stabilizers
\[
 \{h\in N:hgh^{-1}g^{-1}\in N_j\}
\]
then have bounded indices, so their indices stabilize, the subgroups stabilize, and their intersection is the open centralizer of $g$ in $N$. This contradicts the coordinate conclusion since $g\in C$. Consequently each orbit sum of the invariant mass is divisible by $p^{d+1}$ for sufficiently deep level, for every $d$. Thus $\mu(C)=0$.

For any finite quotient, a coset not meeting the centre has zero mass, so the compatible coefficients are supported on the images of the centre. These coefficients lift to a compatible measure on the closed central subgroup, since the induced finite quotient system on that subgroup is cofinal. Conversely a measure on the centre commutes with the Dirac masses, hence with the completed algebra by density and continuity. This proves the identity, including the embedding of the central completed group ring.

\paragraph{The quotient.}
In $\La_A=\Zp[[x-1,y-1,z-1]]$ impose the relations
\begin{equation}\label{subst}
                          y=a,\qquad z=\exp(px).
\end{equation}
The exponential converges $p$-adically in the ring since $n-\vp(n!)\to\infty$. Its constant term in $x-1$ belongs to $1+p\Zp$. Substitution is continuous and has kernel $I=(y-a,z-\exp(px))$ by a triangular change of formal variables. Write $X=x-1$. The quotient is $\Zp[[X]]$, and the induced action is the automorphism
\[
            \sigma(1+X)=q(1+X),\qquad
            \exp(pqx)=\exp(px)^q .
\]
Thus $I$ is stable in both directions.

Write $W=\gamma-1$. The four coordinate generators form a minimal topological generating set (their images modulo $G^p$ form a basis), so the ordered expansion
\[
 \sum_{j\ge0} b_j W^j,\qquad b_j\in\La_A
\]
is unique and every such series exists; see \cite[Theorems 7.20 and 7.21]{DDMS}. In this expansion the topology is the coefficientwise $p$-adic product topology. This can also be seen through finite quotients and the finite-difference basis for the ordered coordinates. The ideal $P=I\La_G$ consists exactly of the series with coefficients in $I$: if $b_j=(y-a)c_j+(z-\exp(px))d_j$, then regrouping the two convergent coefficient series gives the required two-term right-ideal expression. Since $I$ is the kernel of the continuous substitution map, this coefficientwise subspace is closed. It is stable under left multiplication by $\La_A$ and by $\gamma^{\pm1}$ (use $\sigma^{\pm1}(I)=I$). These multipliers generate a dense algebra, so closedness gives a two-sided ideal. This proves that $P$ is also the closed ideal of the two displayed relations.

Consequently $\La_G/P$ has unique ordered series $\sum_{i,j\ge0}c_{ij}X^iW^j$, $c_{ij}\in\Zp$, with relation
\[
 WX=XW+(q-1)(1+X)(1+W).
\]
Write $v$ for the valuation normalized by $v(p)=1$. In particular $v(q-1)=3$. For a nonzero series define its weight to be $\min_{i,j}\{v(c_{ij})+i+j\}$. This number is finite and the ordered monomials give independent symbols at every fixed weight. When sorting a word, an exchange of adjacent $WX$ either preserves weight and reduces its inversion number, or introduces error words of strictly higher weight: every correction term has valuation at least three. For any finite weight cutoff the sorting tree is finite, by ordering first by remaining weight allowance and then inversions. Terms of weight at least $n$ tend to zero in the completed topology as $n\to\infty$. Indeed all but finitely many of the coefficients of bounded bidegree then vanish to high $p$-adic order, and series with bounded finite bidegree determine each fixed weight cutoff. Equivalently the weight filtration is cofinal with the coefficientwise neighbourhoods and is complete and separated. The finite-word multiplication estimate passes to the limits of polynomials by continuity, since the weight subspaces are closed.
It follows that the associated graded ring is the polynomial ring over $\Fp$ on the initial symbols of $p,X,W$: the monomial independence follows from uniqueness of coefficients, and multiplication of initial monomials follows from the sorting estimate. As this is a domain, the lowest-degree symbol of the product of any two nonzero elements is nonzero. Thus the quotient is a domain; the integral constants inject, so in particular $p\notin P$ and $P$ is proper.

The group image is faithful. If $x^u y^v z^t\gamma^b$ has image one, the constant coefficient in $W$ is $(1+X)^u a^v\exp(pt(1+X))=1$, and the coefficient of $W$ is then $b$. Hence $b=0$. The remaining equality is
\[
               (1+X)^u a^v\exp(pt(1+X))=1 .
\]
Logarithmic differentiation gives $u/(1+X)+pt=0$. Thus $u=t=0$, then $v=0$ since $a$ has infinite order.

\paragraph{The relation survives every open restriction.}
We require the following elimination over the actual coefficient field only.
\begin{lemma}\label{norm}
Let $c\in\QQ_p$ have valuation $v_p(c)>1/(p-1)$, and let $M$ be a power of $p$. There exists $F(D,V)\in\Zp\langle D\rangle[V]$, monic of degree $M$ in $V$, such that
\[
 F(B^M,\exp(cB))=0 .
\]
Here $\Zp\langle D\rangle$ is the ring of restricted series, with coefficients tending to zero.
\end{lemma}
\begin{proof}
Over the finite Galois extension $L=\QQ_p(\mu_M)$ form
\[
 H(B,V)=\prod_{\zeta^M=1}(V-\exp(c\zeta B)).
\]
The exponential series is restricted and integral since $v_p(c^n/n!)\to\infty$ and these valuations are nonnegative. The coefficients are invariant under every Galois automorphism of $L/\QQ_p$ (the factors are permuted), hence they are restricted series with coefficients in $\Zp$. Invariance under $B\mapsto\zeta B$ forces the coefficient of $B^r$ to vanish unless $M\mid r$, using a primitive $M$th root. Therefore $H(B,V)=F(B^M,V)$ with the asserted monicity and degree. The factor for $\zeta=1$ gives the claimed vanishing.
\end{proof}

For any open $U$ take $M$ with $x^M,z^M\in U$. Use $c=pM$ in Lemma~\ref{norm}. The element $F(x^M,z^M)$ belongs to $P\cap\Lambda_U$ by \eqref{subst}. Every central element of this contraction lies in the completed algebra of the central $y$-axis. The two quotient maps (with both relations and with $y=a$ alone) coincide on that algebra, and its scalar evaluation embeds into the two-relation quotient. Hence every central element of the contraction is killed on imposing $y=a$ alone. But the latter quotient still has the commutative coefficient subring $\Zp[[x-1,z-1]]$ embedded by the ordered expansion. In it $F(x^M,z^M)$ is nonzero, since the leading term in $z-1$ has coefficient one: the polynomial is monic in $V=z^M=(1+(z-1))^M$ and its other coefficients involve only $x^M$. Therefore the contraction is not centrally generated.

Finally the contraction is faithful and completely prime since the global quotient is a domain. A prime that is a finite intersection of ideals containing it equals one of them by considering their product. For a faithful prime standardness requires central generation. This proves Theorem~\ref{th:first}, including the finite-intersection formulation.

\section{Scope of the machine-checked proof}
The original development used Lean 4.37.1. The accompanying source is adapted to Lean 4.36.0 and Mathlib revision \texttt{fc4f59e5}.
Its terminal declaration is:\par\noindent \texttt{BubbleFormal.}\allowbreak\texttt{mixedCharacteristicTheoremOne}.
It constructs the concrete semidirect product and the completed group rings as compatible families over all open normal subgroups; proves the pro-$p$ and powerful finite-generation criteria, the constant lower $p$-central indices $p^4$, and the existence of a closed, proper, faithful, completely prime horizontal ideal. It proves the contraction is not generated by its ring-central elements for every open subgroup, and excludes a finite intersection of standard ideals through their necessary condition for faithful ideals.
The machine proof uses a different elimination construction from the root-of-unity product in Lemma~\ref{norm}: over each finite scalar quotient, take the characteristic polynomial of the truncated exponential of the cyclic companion matrix of $B^M-D$. Compatibility as the scalar modulus varies gives a norm witness in the actual completed group ring; an explicit monic coefficient proves nonvanishing after imposing only $y=a$. Likewise, the machine proof of the domain property proceeds through reduction modulo $p$ and $p$-adic separation, rather than merely checking a finite associated-graded example.
The formal ideal is expressed as the closure of the two relation generators; the paper proves this coincides with the algebraic right ideal via ordered expansions. That equality is outside the machine-checked statement, and the existence conclusion itself does not need it. The usual identification of the index dimension with analytic dimension is a classical group-theoretic bridge cited in the text, not a formalization of a general $p$-adic manifold theory.
\section*{Methodology}
OpenAI models in Codex developed the original construction and much of the proof and text. The AI assistant Bubble prepared the focused argument and Lean sources. Codex adapted the proofs to Lean 4.36.0 and checked the correspondence with the written argument. No independent human verification or peer review is claimed.

\end{document}